\documentclass[]{article}

\title{Variant Construction and Arithmetic Tensor Geometry}
\author{Jeffrey Zheng}

\begin{document}

\maketitle

\begin{abstract}
Based on published monographs and key papers as a list of records, main concepts among transformers, arithmetic tensor geometry, variant construction and conjugate construction, key connections and differences are briefly discussed.
\end{abstract}

\section{Introduction}
\subsection{New Volume on Variant Construction}

For the authors, 2026 was a memorable year. Following the official publication of Volume I of the Chinese monograph on the Variant Construction \cite{Zheng21a} by Science Press in 2021, the editing and proofreading of Volume II began in 2022. Inspired by cutting-edge AI advancements, the cover design of Volume II visually illustrates the hierarchy and relationship between the Variant Construction and future intelligent computing. After five years of meticulous preparation and multiple rounds of editing and revisions, Volume II of the Chinese monograph on the Variant Construction \cite{Zheng27} was completed and proofread in October 2026. It passed the approval process of Science Press, was officially bound, and will be officially released globally after New Year's Day 2027.

\subsection{Coding Schemes in Transformers}
The core of today's large-scale models, the transformer system, geometricizes language objects, using letter encodings as primitives. These primitives are combined and expanded into token encodings, which form the basis for inference operations. All primitives, tokens, and semantics (the semantic features generated by the current token based on context – the token sequence) are represented as a point in a high-dimensional/ultra-high-dimensional feature vector space. The similarity between semantics is measured by the correlation between feature vectors, and then sorted using classification functions to form a metric.

In cutting-edge AI hierarchical structured large models, there are typically dozens to hundreds of intermediate feature clusters, with each layer treating the semantic vector of the previous layer as a token. Various feedback iterative mechanisms are used to dynamically adjust the clustering relationships between tokens, seeking various distribution patterns and symmetric/anti-symmetric/skew-symmetric combination rules. The appropriate meaning of high-level semantics is found within the distribution of lower-level semantic features. In cutting-edge AI applications, transformers demonstrate exceptional capabilities, uncovering and expanding the equivalence between different languages. In multilingual translation and conversion scenarios, they seamlessly switch between different descriptions.

\subsection{Landmark Year 2026}
2026 is a landmark year for the development of artificial intelligence, with a series of groundbreaking advancements that are remarkable.

September 8th OpenAI announced: Explosive solutions to the Millennium Problem, the Navier-Stokes equations: documentation + Lean formal proof code. 

November 20th Alpöge announced: Anthropic Claude model proves the Riemann Hypothesis (and the generalized Riemann Hypothesis) + Lean formal proof code. 

December 10th OpenAI \& Anthropic announced: Proofs of the Extended Riemann Hypothesis, the abc conjecture, the Vojta conjecture, the Beer conjecture, and constructing a counterexample to the four-dimensional smooth Poincaré conjecture. 

December 19th OpenAI released: A proof scheme for the Millennium Problem, the BSD conjectures (Birch and Swinnerton-Dyer conjectures).

In December 17 2026, Science magazine named "AI Revolutionizing Mathematics" \cite{Science26} its Breakthrough of the Year. The deep collaboration between large models and the Lean formal verification tool was a prime example of this breakthrough. Based on new mathematical proof models, within a few months, cutting-edge AI systems successively provided proofs or counterexamples for several Millennium Prize Problems and Centennial Conjectures, rewriting traditional rules of verification, understanding, and attribution in mathematics.

Although the final confirmation of these results still requires verification by top human experts and will take time, the AI documentation, Lean formal proof code, and mechanisms provided by this series of explorations will ensure that the series of breakthroughs in exploring unsolved mathematical problems in 2026 will be recorded in the history of world scientific and technological development.

\subsection{OpenAI Preprint}
In December 2026, OpenAI announced that all of these breakthroughs stemmed from a type of mathematical foundation that had been neglected by the contemporary mathematical community: arithmetic tensor geometry.

On December 12, 2026, OpenAI released the preprint "Arithmetic Tensor Geometry" \cite{OpenAI26} online. The page 52 of the document describes the bitonic network by K.E. Batcher, a master of parallel classification algorithms, occupying a crucial position within packing short steps and permutation tensors. 

This type of parallel classification mechanism occupies a core position in modern parallel computing systems; it determines object features, forms ordered  indices, establishes order from local to global, automatically forms feature clusters, and completes classification.

In the world of traditional computer algorithms, sorting/classification algorithms rank at the top. Complex multivariate tensor clusters are recursively reduced to the most basic 01 representation through tensor-matrix-vector iterations. The computational function is then achieved at high speed with the help of modern parallel distributed GPUs/CPUs through extended 01 sequences.

\subsection{Tensor Geometry and Variant Construction}
From a logical and mathematical perspective, the foundation of arithmetic tensor geometry lies in constructing integers using 0 and 1 variables, and then utilizing abstract mathematical rules such as group-ring-fields to process tensor geometric objects with algebraic characteristics based on metaphysical rule patterns. A systematic exploration of these fundamental rules on meta levels is also contained in the first and second volumes of the monograph on the Variant Construction, as well as in its series of papers and monographs on the Variant Construction \cite{Zheng19,Zheng21b,Zheng27} and the Conjugate Construction\cite{Zheng94a,Zheng23}.

\subsection{Gratitude}
Thanks to OpenAI for the timely release of the preprint, the author has the opportunity to briefly describe the work completed in "the Conjugate Construction and the Variant Construction" based on the core historical events of its origin and development, and the differences and connections between it and "Arithmetic Tensor Geometry" and the foundations of future intelligent computing. This article is written for future reference.

\section{Starting Point on Variant Construction}
In 1979, after completing my first year of graduate school, I began research on non-numerical parallel algorithms under the guidance of Academician Qing-shi Gao . After several months of reading and research, I extracted several sets of the most promising parallel models from the published sorting/classification algorithms as the main reference direction, and the bitonic merging sorting algorithm proposed by Batcher \cite{Batcher68} was the optimal form among them.

\subsection{Parallel Sorting Algorithms}
After several months of in-depth discussion, deliberation, and construction, utilizing Knuth's 0-1 principle\cite{Knuth98}, permutation groups, finite groups, symmetric groups, Galois groups, computational complexity, measure theory, probability theory, and other combinatorial algorithm construction tools, I successfully constructed a new class of merging sorting algorithms, including the duodirun merging parallel sorting algorithm and the magic order merging sorting algorithm. This was presented as my master's thesis, and in 1981 I became one of the first graduates of the Graduate School of the Chinese Academy of Sciences. Subsequently, the duodirun merging parallel sorting algorithm \cite{Zheng83a} became the first English paper published 1983 in an international information process journal during my academic career.

\subsection{Hypercube Interconnection}
After graduating in 1981, I joined the Institute of Computing Technology (ICT) of the Chinese Academy of Sciences to continue my research on parallel algorithmic models, focusing on the interconnection network between parallel processors and high-speed memory. From 1981 to 1983, my research concentrated on interconnection using a hypercube connection structure, based on tools such as sorting network feature decomposition patterns: ordered/reverse, symmetric/anti-symmetric/skew-symmetric, commutation/rotation group, and m-adic permutation representation.

\subsection{Regular Transformation Structure}
In August 1982, the Regular Transformation Structure was proposed: based on the meta-rules formed by the regular transformation structure, a series of multi-level interconnection network structures are simulated in an orderly manner. These include modular simulations on a series of network connection structures proposed by Professor Tse-yun Feng \cite{Feng}, such as Data Manipulator Network DMN (1974 TY Feng), Baseline Network BN (1980 TY Feng), Omega Network $\Omega$ (1975 Duncan H. Lawrie), Flip network FN (1976 KE Batcher), and regular SW Banyan network SBN (1973 LR Goke \& GJ Lipovski).

\subsection{Unforgettable issues}
In addition, the connection construction patterns of multi-ary permutation networks was completed using the m-adic transformation mode, establishing the corresponding transformation group theory foundation and initial design on parallel switching gates as Small-Scale Integrated SSI circuit modules. Unfortunately, this series of abstract mathematical structure studies and SSI chip dream could not find a suitable foothold. After subsequent paper submissions, only the parallel sorting algorithm series was officially published\cite{Zheng83b}-\cite{Zheng83d}, while the others became unforgettable memories.

\subsection{Further Explorations}
Since the 1980s, along with the path of constructing new parallel sorting algorithms, how to effectively utilize permutation transformation patterns to accurately plant the seeds from logic, arithmetic to m-adic periodic modular and complex number operations has provided effective support for subsequent in-depth application explorations.

From the Antialiasing Zoom Algorithm for Binary Images \cite{Zheng88} (parallel algorithm on balanced 01 features, parallel imaging computation) completed at ICT in 1987, to the doctoral dissertation \cite{Zheng94a} submitted to Monash University in 1994, which established the conjugate transformation  of regular plane lattices for binary image (the four regular plane lattices: {3, 4, 6, 8} connections, 01 balanced feature classification + dynamic feature transformation = Conjugate Transformation)\cite{Zheng92}-\cite{Zheng94a}, to the proposal of variant logic \cite{Zheng10}-\cite{Zheng13} (n-ary binary variables, state space symmetric group + complementary group = Variant Logic) in 2010, to the English monograph on the Variant Construction \cite{Zheng19} published by Springer Nature in 2019 (Variant Logic, Variant Measurement, Variant Map  + Typical Applications), to the first volume of the Chinese monograph on the Variant Construction \cite{Zheng21b} published by Science Press in 2021, to the English monograph on the Conjugate Construction of Quantum Optics \cite{Zheng23} published by Nova Publishing in the United States in 2023 (n-ary conjugate complex variable tensor space, using Cobit (4 tokens) to enhance Qubit (2 tokens) to complete conjugate state description), to the second volume of the Chinese monograph on the Variant Construction \cite{Zheng27} completed in 2026.

\section{Countable Measures}
\subsection{Counting Invariant Numbers in Variant Construction}
In the variant construction \cite{Zheng19,Zheng21b,Zheng27}, this series of explorations begins with n-ary 0-1 variables, constructing $2^n$ states using integer combinations. The $2^{2^n}$ set of functions expands these $2^n$ states using permutations, forming a $(2^n)!$ tensor symmetric group. Using the $2^n$ state index vector, complementary $2^{2^n}$ tensor states are constructed under 0-1 selection, forming a $(2^n)!\times 2^{2^n}$ tensor configuration space. Based on the clustering characteristics of quantized primitives such as meta-variables, characteristic states, permutation clusters, complementary representations, configurations, and characteristic configurations, a hierarchical structured architecture is formed, ranging from simple to super-complex, with consistent formal specifications, satisfying automatic calibration and arbitrary tensor representation.

\subsection{Counting Invariant Numbers in Conjugate Construction}
The conjugate construction is the core of the variant construction \cite{Zheng93a,Zheng23}, provides a complete minimal abstract structure covering clustering partitions, typically with $n$ classes, containing $2n$ conjugate categories in partitions, corresponding to a state space of $2^{2n}$. In the $m$-ary 0/1 variables, there are $2^m$ states, divided according to 0/1 features, corresponding to two groups of conjugate states, each group providing $n$ classes, for a total of $2n$ categories, corresponding to a representation space of $2^{2n}$. When $n = 2^{m-1}$, the representation space is $2^{2^m}$. The hierarchical structure of conjugate system ($0 < n \leq 2^{m-1}$) potentially utilizes a dynamic partitioning pattern of $2^{m-1}–1$ groups to describe a $2^{2^m}$ function space. This hierarchical structured description potential paves the way for future high-performance intelligent computing.

\subsection{Typical Applications}
This series of structural generation features shows useful for future intelligent computing, it provides conjugate complex numbers extending from 0 and 1 to integers, as well as a wide range of extended structures and rich application examples. These range from image analysis, content-based image retrieval, higher performance imaging analysis, FPGA implementation, cryptographic sequence analysis, gene sequence analysis, to ECG and EEG sequence analysis etc. \cite{ZhengR}-\cite{Zheng27}

From a structural support perspective, the logical foundation of arithmetic geometry is supported by variant logic, the detailed core measurement combination formula is provided by variant measurement, and the visual large-scale diagrammatic and statistical analysis structure is supported by variant map.

\section{Formal Verifications Required}
The Variant Construction series may provide the meta structural support for the arithmetic tensor geometry pioneered by AI. Since the Variant Construction monographs have been published earlier, (similar to Professor TY Feng’s work \cite{Feng}: proved a series of models: BN, $\Omega$, modified DMN, FN, Indirect Binary n-Cube and SBN  are topologically equivalent), it is necessary for the latest AI systems to find complete matching content from their internal rule systems. 

We are looking for hearing further progress in clear comparison and verification using the Lean code and formal documentations.

\section{Further Exploration Issues}
From the perspective of meta-structure, arithmetic tensor geometry corresponds to the organization and regularity of geometric space from basic arithmetic to applied geometry, and from a metaphysical level, describing the structure and rules of geometric space. This hierarchical organizational feature corresponds at the level of principle to the gradual projection from abstract mathematics to solving specific real-world problems.

Parallel classification network structures occupy a core position in machine learning. Long before cutting-edge AI applications became widespread, sorting functionality had already become a fundamental support for compilers, database systems, remote interaction, and feature classification.

Based on the principle of parallel classification, for any $N$ features, the classification complexity is confirmed to be on the order of $O(N\times \log^2 N)$ and the classification complexity of a serial sorting algorithm to be on the order of $O(N\times \log N)$ optimally.
This provides the underlying support for advanced parallel computer systems to display ranking features. Whether it is a widely used example such as multi-branch decision trees, family trees, or gene trees, it demonstrates the core position of this type of function in the applications.

\subsection{Paradoxes in Parallel Computing}
In classic 01 logic systems, for combinations of multiple monotons, the system has an output function scheme to inherently lack the characteristic intrinsic logical paradox of balancing the handling of opposite states. For example, implementing a logic formula, the Conjunctive Normal Form CNF (AND of ORs, 0 state collection) and the Disjunctivet Normal Form DNF (OR of ANDs, 1 state collection) are commonly used, and each output formula can only choose one of the normal forms, and cannot choose both normal forms at the same time, this type of formula is beyond classical 01 logic.

Although a series of interesting characteristic indicators can be obtained under the conditions of probability measure and iterative approximation, an inherent logical paradox arises when dealing with 01 state clusters at the same time.

\subsection{Two Paradoxes}
When arithmetic tensor geometry objects involve dynamic characteristics, a series of paradoxes arise: connection paradoxes, group paradox \cite{Zheng21b,Zheng22,Zheng23,Zheng26}. For example, Schrödinger's cat in quantum mechanics discusses the simultaneous probability existence of life and death. Gödel's uncertainty principle shows that the possible state space is far larger than the uncertain states following the encoding space.

\section{Variant Solutions}
The variant construction provides sufficient coding space to pairs of input/output recursions for 01 states at the basic level, and supports fine-grained description features of the system's intrinsic states undergoing simultaneous changes in a non-paradoxical description manner.

These patterns start with 0 and 1 vectors, combining to form basic natural number sequences, which interact to form tensor patterns. For clusters of underlying state features, they provide variable measurements for describing massive spaces, using quantifiable cluster features through combination and partitioning to distinguish various classification clusters. Based on polynomial formulas, they provide quantitative formula descriptions for a series of intractable problems associated with dynamic systems, offering quantitative analysis tools for detailed descriptions and the overall system.

Further interfaces are provided for illustrating all feature variables that can be transformed into probability distributions and projections, facilitating subsequent global and local analysis and refined synthesis. 

Through 50 years of in-depth exploration, the monograph includes a wealth of typical application examples for reference.


\begin{thebibliography}{9}
\bibitem{Science26} Science's 2026 Breakthrough of the Year: Math's Metamorphosis. 17 Dec 2026.\\ http://www.science.org/content/article/breakthrough-2026
\bibitem{OpenAI26} OpenAI, Arithmetic Tensor Geometry,\\ http://github.com/openai/math/blob/main/preprints/Arithmetic-tensor-grometry-December-11-2-26/paper.pdf
\bibitem{Batcher68}  K.E. Batcher (1968). Sorting networks and their applications. Proc.AFIPS Spring Joint Computer Conference. 307-314
\bibitem{Knuth98} D. E. Knuth(1977) The Art of Computer Programming, Vol. 3: Sorting and Searching. First Edition, Addison-Wesley 1977
\bibitem{Feng} Chuan-Lin Wu and Tse-Yun Feng. On a Class of Multistage Interconnection Networks, IEEE Transactions on Computer vol. C-29, no. 8 694-702, 1980 doi:10.1109/TC.1980.16757651
\bibitem{ZhengR} Jeffrey Zheng’s English publications (1983-2023) on ResearchGate:\\ http://www.researchgate.net/profile/Jeffrey-Zheng/publications

\bibitem{Zheng83a}	Zhi-Jie Zheng, The Duodirun Merging Algorithm: A New Fast Algorithm for Parallel Merging, Information Process Letters, 17(3):167-168 DOI:10.1016/0020-0190(83)90058-3
\bibitem{Zheng83b} Zheng Zhijie (1983). A novel fast parallel merging algorithm—The Duodirun Parallel Merging Algorithm (I) [J]. Chinese Journal of Computers, 1983(02):49-57 DOI:CNKI:SUN:JSJX.0.1983-02-006. 
\bibitem{Zheng83c}	 Zheng Zhijie. A novel fast parallel merging algorithm—The Duodirun Parallel Merging Algorithm (II) [J]. Chinese Journal of Computers, 1983 (04),49-57  DOI:CNKI:SUN:JSJX.0.1983-04-005.
\bibitem{Zheng83d}	 Zhi-Jie Zheng (1984). A Magic Order Merging Sorting Algorithm. (Chinese Journal of Computers) DOI:CNKI:SUN:JSJX.0.1984-05-003
\bibitem{Zheng88} Zhi-Jie Zheng	(1988). A STRUCTURED ADDITION ANTIALIASING ZOOM ALGORITHM FOR BINARY IMAGES Chinese Journal of Computers, 1988 (1)
\bibitem{Zheng92}	Zheng, Z., Maeder, A.J. (1992). The Conjugate Classification of the Kernel Form of the Hexagonal Grid. Kunii, T.L., Shinagawa, Y. (eds) Modern Geometric Computing for Visualization. Springer, Tokyo, pp73–89. https://doi.org/10.1007/978-4-431-68207-3\_5
\bibitem{Zheng93a}	Zheng, Z.J. (1993). A Necessary Condition of Block Edge Detection and Hierarchical Representations of the Kernel Form of the Hexagonal Grid. Thalmann, N.M., Thalmann, D. (eds) Communicating with Virtual Worlds. CGS CG International Series. Springer, Tokyo. https://doi.org/10.1007/978-4-431-68456-5\_46  
\bibitem{Zheng93b}	Zheng, Z.J., Maeder, A.J. (1993). The Elementary Equation of the Conjugate Transformation for the Hexagonal Grid. Falcidieno, B., Kunii, T.L. (eds) Modeling in Computer Graphics. IFIP Series on Computer Graphics. Springer, Berlin, Heidelberg. https://doi.org/10.1007/978-3-642-78114-8\_2
\bibitem{Zheng94}	Z.J. Zheng (1994). Conjugate Transformation of Regular Plane Lattices for Binary Images, Ph.D Thesis, Department of Computer Science, Monash University\\ 
https://bridges.monash.edu/articles/thesis/Conjugate\_transformation\_of\_regular\_plane\_lattices\_for\_binary\_images/14973810  
\bibitem{Zheng94a}	Z.J. Zheng (1994). Three Configurations of Block Edge Detections for Binary Images of the Hexagonal Grid. Foundations of Computer Graphics, J. Chen, N. Thalmann, Z. Tang and D.Thalmann (eds), World Scientific 307-321 https://doi.org/10.1142/9789814503860\_0021  
\bibitem{Zheng94b} Z. J. Zheng (1994) "An efficient scheme of simple network detection for binary images of the hexagonal grid," Proceedings of TENCON'94 - 1994 IEEE Region 10's 9th Annual International Conference on: 'Frontiers of Computer Technology', 1994, pp. 304-308 vol.1, doi: 10.1109/TENCON.1994.369288.
\bibitem{Zheng95a}	Zhi Jie Zheng and C. H. C. Leung (1995). "Quantitative measurements of feature indexing for 2D binary images of hexagonal grid for image retrieval", Proc. SPIE 2420, Storage and Retrieval for Image and Video Databases III, (23 March 1995); https://doi.org/10.1117/12.205283
\bibitem{Zheng95b}	C. H. C. Leung and Z. J. Zheng (1995). "Image data modeling for efficient content indexing," Proceedings. International Workshop on Multi-Media Database Management Systems, 1995, pp. 143-150, doi: 10.1109/MMDBMS.1995.520433.  
\bibitem{Zheng96a}	Z. J. Zheng and C. H. C. Leung (1996). "Automatic image indexing for rapid content-based retrieval," Proceedings of International Workshop on Multimedia Database Management Systems, 1996, pp. 38-45, doi: 10.1109/MMDBMS.1996.541852.
\bibitem{Zheng96b}	Z.J. Zheng, C.H.C. Leung (1996). Visualising Global Behavior of 1D Cellular Automata Image Sequences in 2D Maps, Pattern Formation, Fractals and Statistical Mechanics, M.T. Batchelor, B.I. Henry (Eds), Physica A Statistical and Theoretical Physics, Volum 233, Nos. 3-4, 785-800, North-Holland  https://www.sciencedirect.com/science/article/abs/pii/S0378437196002002  
\bibitem{Zheng96c}	Zhi J. Zheng \& Clement H.C. Leung (1996) Graph Indexes of 2D-Thinned Images for Rapid Content-Based Image Retrieval, Journal of Visual Communication and Image Representation, Volume 8, Issue 2, June 1997, Pages 121-134 DOI: 10.1006/jvci.1997.0347
\bibitem{Zheng97}	Zheng, Z., Pantelis, C., Leung, C., Wong, M., Velakoulis, D. (1997). Extracting complex tissues of MRI brain images using conjugate transformation for medical visual information systems. In: Leung, C. (eds) Visual Information Systems. Lecture Notes in Computer Science, vol 1306. Springer, Berlin, Heidelberg. https://doi.org/10.1007/3-540-63636-6\_10
\bibitem{Zheng01a}	Zhou, M., Zheng, J., Williams, A., Alexander, B. (2001). A Web-based Bidding Workbench for Global Manufacturing. In: Mo, J.P.T., Nemes, L. (eds) Global Engineering, Manufacturing and Enterprise Networks. DIISM 2000. IFIP — The International Federation for Information Processing, vol 63. Springer, Boston, MA. https://doi.org/10.1007/978-0-387-35412-5\_24
\bibitem{Zheng01b}	Zheng, J., Zhou, M., Mo, J., Tharumarajah, A. (2001). Background and Foreground Knowledge in Knowledge Management. In: Mo, J.P.T., Nemes, L. (eds) Global Engineering, Manufacturing and Enterprise Networks. DIISM 2000. IFIP — The International Federation for Information Processing, vol 63. Springer, Boston, MA. https://doi.org/10.1007/978-0-387-35412-5\_39
\bibitem{Zheng01c}	Wen, C.W., Liu, H., Wen, W.X., Zheng, J. (2001). A Distributed Hierarchical Clustering System for Web Mining. In: Wang, X.S., Yu, G., Lu, H. (eds) Advances in Web-Age Information Management. WAIM 2001. Lecture Notes in Computer Science, vol 2118. Springer, Berlin, Heidelberg. https://doi.org/10.1007/3-540-47714-4\_10
\bibitem{Zheng04} Jeffrey Zheng, Christian Zheng, Tosiyasu L. Kunii (2004). CONCEPT CELL MODEL FOR KNOWLEDGE REPRESENTATION, International Journal of Information Acquisition 1(2):149-168 DOI: 10.1142/S021987890400015X
\bibitem{Zheng05a}	Zhi J. Zheng \& Clement H.C. Leung (2005). Content-based retrieval using random verification of 1D cellular automata images Content-Based Search and Retrieval. Visual Information Systems,  Lecture Notes in Computer Science( LNCS Volume 1306) ,  Clement Leung (Eds), Springer 2005, 151–161 https://link.springer.com/chapter/10.1007/3-540-63636-6\_9 
\bibitem{Zheng05b}	Jeffrey Zhi-jie Zheng, Liang Lu and Yinfu Xie (2005). "Towards automated mammograph image analysis," 2005 IEEE International Conference on Information Acquisition, 2005, pp. 6 pp.-, doi: 10.1109/ICIA.2005.1635059. 
\bibitem{Zheng05c} Chen Wei. Implementation of "Conjugate Transformation" Image Processing Method using FPGA [D]. Kunming University of Science and Technology, 2005
\bibitem{Zheng07}	B. Cai, C. Zheng, S. Yang and J. Z. J. Zheng (2007). "Mixed Query Image Retrieval System," 2007 International Conference on Information Acquisition, 2007, pp. 451-456, doi: 10.1109/ICIA.2007.4295776.
\bibitem{Zheng10}Jeffrey Zheng and Chris Zheng. A framework to express variant and invariant functional spaces for binary logic. Front. Electr. Electron. Eng. China 5(2), 163-172, 2010 Higher Education Press and Springer. http://www.springerlink.com/content/91474403127n446u/
\bibitem{Zheng11}	Jeffrey Zheng, Christian Zheng, Tosiyasu L. Kunii (2011). A Framework of Variant Logic Construction for Cellular Automata. Cellular Automata - Innovative Modelling for Science and Engineering, Chapter: 16, InTech Press,  Alejandro Salcido (Eds),  April 2011 DOI: 10.13140/2.1.4071.5208
\bibitem{Zheng12a}	Jeffrey Zheng, Christian Zheng, Tosiyasu L. Kunii (2012). From Conditional Probability Measurements to Global Matrix Representations on Variant Construction – A Particle Model of Intrinsic Quantum Waves for Double Path Experiments. Advanced Topics in Measurements, Chapter: 17, InTech Press, Md. Zahurul Haq (Eds),  March 2012  DOI: 10.5772/39109
\bibitem{Zheng12b}	Jeffrey Zheng, Christian Zheng, Tosiyasu L. Kunii (2012). From Local Interactive Measurements to Global Matrix Representations on Variant Construction – A Particle Model of Quantum Interactions for Double Path Experiments, IAdvanced Topics in Measurements, Chapter: 18, InTech Press, Md. Zahurul Haq (Eds),  March 2012  DOI: 10.5772/36296
\bibitem{Zheng13}	Jeffrey Zheng, Christian Zheng, Tosiyasu L. Kunii (2013). Interactive Maps on Variant Phase Spaces.  Emerging Applications of Cellular Automata, Chapter: 6 ,  InTech Press,  Alejandro Salcido (Eds), May 2013 DOI: 10.5772/51635
\bibitem{Zheng19}	Jeffrey Zheng (2019). Variant Construction from Theoretical Foundation to Applications (410 Pages) Springer Nature Press. https://link.springer.com/book/10.1007/978-981-13-2282-2  

\bibitem{Zheng21a}	Jeffrey Zheng, Yuan Fan, Tao Hong, Yi-Fang Chang (Eds) (2021) EC Neurology Special Issue 2021, EC Neurology https://www.ecronicon.com/specialissue21\_neurology.php 
\bibitem{Zheng21b} Jeffrey Zheng (2021). Variant Construction Theoretical Foundation and Applications, Vol. I: Theoretical Foundation and Applications. Science Press, Beijing 2021
https://mp.weixin.qq.com/s/qxUyVoMGWkKHJ0vX6O5VHQ
\bibitem{Zheng21c} Jeffrey Zheng, Zhigang Zhang, Yang Zhou (2021). Spread of SARS-CoV-2 Genomes on Genomic Index Maps of Hierarchy - Compared with B.1.1.7 Lineage on BLAST”. EC Neurology 13.7 (2021): 01-29. https://www.ecronicon.com/ecne/ECNE-13-00913.php
\bibitem{Zheng22} Jeffrey Zheng (2022). Resolving Logic Paradoxes to Establish Meta Knowledge Intelligent Construction, Journal of Computer Sciences (Chinese), 2022(1) 9-16\\
 https://www.jsjkx.com/CN/10.11896/jsjkx.210700023
\bibitem{Zheng23}	Jeffrey Zheng (2023). Conjugate Construction of Quantum Optics – From Foundation to Applications,  https://novapublishers.com/shop/conjugate-construction-of-quantum-optics-from-foundations-to-applications
\bibitem{Zheng27} Jeffrey Zheng (2026). Variant Construction Theoretical Foundation and Applications, Vol. II: Core Application and Explorations. Science Press, Beijing 2027
\end{thebibliography}
\end{document}